\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Bounded representatives and directional approximation at critical smoothness},
pdfauthor={Ziming Wang},
pdfsubject={Critical function spaces and Hodge projections}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\dot F}
\newcommand{\B}{\dot B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\cM}{\mathcal M}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\dd}{\mathrm d}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\av}{\operatorname{avg}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Pair}[2]{\langle #1,#2\rangle}
\allowdisplaybreaks[1]
\title{\bfseries Bounded representatives and directional\\ approximation at critical smoothness}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
Let $1<p,q<\infty$ and $s=d/p$. We answer both questions in Open Problem~1.3 of
Bousquet, Russ, Wang and Yung \cite{BRWY}. A bounded approximant to a function in
$\F^s_{p,q}(\R^d)$ can have arbitrarily small derivative errors in $\F^{s-1}_{p,q}$
in $k$ prescribed coordinate directions, with uniform bounds at each tolerance, exactly when
$k\le p$ for $1\le k<d$. For differential forms of every degree from $1$ to $d-1$, we
obtain bounded representatives in the original space with the same exterior derivative.
This holds also for the Besov scale and for both endpoint fine indices in the two scales.
The proof uses estimates for vector integrals over nested cubes. On the torus we obtain
bounded solutions of the divergence equation with gradients in weak $L^d$ for mean-zero
data in weak $L^d$.
\end{abstract}
\begingroup
\small
\linespread{0.95}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}

Suppose that $g$ has mean zero on $\T^d$, where $d\ge2$. The equation $\Div Y=g$ has a
solution with $\nabla Y\in L^d$ whenever $g\in L^d$. Bourgain and Brezis \cite{BB03}
showed that one can choose this solution to be bounded as well. Their subsequent theorem
for differential forms \cite{BB07} gives a bounded representative of each form of degree
$1\le\ell<d$ in $\dot W^{1,d}$, with the same exterior derivative and the same Sobolev
regularity. They asked in \cite[Open Problem~2]{BB07} whether this remains true at orders
$0<s<d$, $s\ne1$, with $p=d/s$.

The approximation argument for the first-order problem controls selected derivatives of
the error. Bousquet, Russ, Wang and Yung \cite[Theorems~1.1 and~1.2]{BRWY} extended it to
critical Triebel--Lizorkin spaces $\F^s_{p,q}(\R^d)$, $1<p,q<\infty$. They approximate
in $k$ coordinate directions for $k<\min(p,d)$ and obtain bounded representatives of
$\ell$-forms when $d-\ell\le k$. For a coefficient of an $\ell$-form, only derivatives
in the $d-\ell$ complementary directions occur in the exterior derivative. This explains
how the restriction on $k$ enters the argument for forms. In \cite[Open Problem~1.3]{BRWY}
the authors ask if both theorems hold with the sole restriction $k<d$.

We shall see that the two questions have different answers. For example, when $d=4$
and $p=2$, approximation in three directions fails. Nevertheless, every one-form in
the critical space has a bounded representative of the required regularity.

Two recent approaches to the problem for forms use duality. Ars\'enio \cite{ArsA}
studied the trace-free part of the Hodge projection. His further results
\cite[Theorems~1.1 and~1.2]{ArsB} cover $1\le q\le p\le2$ in the Besov scale and
$1<p\le q\le2$ in the Triebel--Lizorkin scale. Dai, Deng, Shi, Wu and Yang
\cite[Theorem~1.1 and (1.4)]{DDSWY} give a projection estimate and bounded
representatives in the full Bessel potential range $1<p<\infty$, $q=2$.
In these statements one can bound the representative by the norm of the exterior
derivative by first removing the closed part of the input.

For a field satisfying an exact Fourier constraint, the endpoint estimates of
Stolyarov \cite{Sto} give strong control of its Riesz potential. The difficulty here
is to allow an error in the constraint. Subtracting the error may destroy the $L^1$
bound on the field. We work with the vector integral over each cube. When a cube is
subdivided, the sum of the lengths of the new integrals increases by a nonnegative
amount. The total increase over the entire grid is bounded by the $L^1$ norm. Keeping
this error separate lets us test for concentration with smooth forms and estimate
the projection error by a supremum over frequency scales.

\subsection{Main results}

We use homogeneous spaces modulo polynomials, write $\dd$ for exterior differentiation
and use the same notation for a function space and its finite direct sums.
Section~\ref{sec:forms} explains the choice of BMO representatives.

\begin{theorem}\label{th:direction}
Let $1<p,q<\infty$, $s=d/p$, $1\le k<d$, and
$X=\F^s_{p,q}(\R^d)$, $Z=\F^{s-1}_{p,q}(\R^d)$. The following
property holds if and only if $k\le p$. For every $\epsilon>0$ there
exists $C_\epsilon$ such that every $u\in X$ has an approximant
$Y\in L^\infty\cap X$ satisfying
\begin{equation}\label{eq:direction}
\|Y\|_\infty+\|Y\|_X\le C_\epsilon\|u\|_X,\quad
\sum_{i=1}^k\|\partial_i(u-Y)\|_Z\le\epsilon\|u\|_X .
\end{equation}
\end{theorem}

The strict inequality $k<p$ is the range of \cite[Theorem~1.1]{BRWY}.
Our proof treats that range and $k=p$ together. A logarithmic cutoff in the first $p$
variables gives the gain at equality. In the opposite range $k>p$, a potential acting on
just the first $k$ variables obstructs approximation.

\begin{theorem}\label{th:forms}
Let $1<p<\infty$, $1\le q\le\infty$, $s=d/p$, and $1\le\ell<d$.
Let $X^\alpha$ denote either $\F^\alpha_{p,q}(\R^d)$ or
$\B^\alpha_{p,q}(\R^d)$. Every $\ell$-form $U\in X^s$ admits an
$\ell$-form $Y\in L^\infty\cap X^s$ such that
\begin{equation}\label{eq:forms}
\dd Y=\dd U,\quad
\|Y\|_\infty+\|Y\|_{X^s}\le C\|\dd U\|_{X^{s-1}} .
\end{equation}
In addition, every $U\in\F^s_{p,\infty}$ can be written
\begin{equation}\label{eq:strong}
U=Y+V,\quad \dd V=0,\quad
\|Y\|_\infty+\|V\|_{\F^s_{p,1}}\le C\|U\|_{\F^s_{p,\infty}} .
\end{equation}
The representatives in the two assertions may differ.
\end{theorem}

In \eqref{eq:strong} the closed correction has fine index one, even though the data
have fine index infinity. In \eqref{eq:forms} the size of the bounded representative
depends only on $\dd U$. For nonintegral $s$ the choice $\B^s_{p,p}$ gives the
Slobodeckij interpretation of the question in \cite{BB07}. The choice $\F^s_{p,2}$
gives the Bessel potential interpretation, including the usual integer orders.
The Besov case $q=1$ also follows directly from Bernstein's inequality after projection.
Corollary~\ref{cor:domain} treats bounded Lipschitz domains with restriction norms.

Curc\u a \cite{Cur} studied the periodic divergence equation on real interpolation
spaces between $L^\infty$ and a space with the bounded representative property.
We consider the Lorentz scale directly.

\begin{theorem}\label{th:lorentz}
Let $1\le b\le\infty$ and $d\ge2$. If $g\in L^{d,b}(\T^d)$ has
mean zero, there is a vector field $Y$ on $\T^d$ with
$$
\Div Y=g,\quad
\|Y\|_\infty+\|\nabla Y\|_{L^{d,b}}\le C_{d,b}\|g\|_{L^{d,b}} .
$$
In particular the spaces of mean-zero functions with gradients in
$L^{d,b}$ for $d\le b\le\infty$ satisfy the stronger decomposition
in \cite[(1.10)]{BB03}.
\end{theorem}

Cohen, DeVore and Tadmor \cite{CDT} discuss bounded solutions for weak $L^d$ data
via duality. At $b=\infty$ the additional conclusion here is the weak $L^d$ estimate for the
gradient of the same solution. We also give examples that distinguish the two requirements
following \cite[(1.10)]{BB03}.

\subsection{Organization}

Sections~\ref{sec:tree} and~\ref{sec:graph} establish the estimates on cubes and their
application to the Hodge projection. Section~\ref{sec:forms} proves
Theorem~\ref{th:forms} and its domain version. Sections~\ref{sec:negative}
and~\ref{sec:critical} give the necessary and sufficient conditions for directional
approximation. Section~\ref{sec:lorentz} proves the periodic result.
Section~\ref{sec:example} treats Riesz transforms on intermediate spaces.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item We fix $d\ge2$, $1<p<\infty$, $r=p/(p-1)$ and $s=d/p$. We use the Fourier phase
$-2\pi i x\cdot\xi$ and write $\T^d=\R^d/\Z^d$, with normalized volume.
The pairing is bilinear, also for complex coefficients.
\item Let $\Delta_j$ be the multiplier with symbol $\varphi(2^{-j}\xi)$, where $\varphi$
is real, even, smooth and supported in a compact annulus, and the symbols sum to one
for $\xi\ne0$. An enlarged cutoff $\widetilde\Delta_j$ has these support and regularity
properties and equals one on the support of $\Delta_j$. We write $\cS_0$ for the
Schwartz functions with compact Fourier support away from zero. They determine
tempered distributions modulo polynomials.
\item With the usual dyadic description of function spaces \cite{Tri} we use the norms
$$
\|u\|_{\F^\alpha_{p,q}}
=\|(2^{j\alpha}\Delta_j u)_j\|_{L^p(\ell^q)},\quad
\|u\|_{\B^\alpha_{p,q}}
=\|(2^{j\alpha}\Delta_j u)_j\|_{\ell^q(L^p)} .
$$
For inhomogeneous norms we combine $j\le0$ into a single low frequency cutoff.
\item We write $\cM$ for the uncentered maximal operator over cubes.
The notation $A\lesssim B$ means $A\le CB$, and $A\sim B$ means both inequalities.
Constants may depend on the dimensions, indices and fixed cutoffs. We specify their
dependence on auxiliary parameters when taking limits or absorbing terms.
\end{itemize}

\section{Vector integrals on nested cubes}\label{sec:tree}
\subsection{An error with summable total mass}

Fix $f\in L^1(\R^d;E)$, where $E$ is a real or complex Euclidean space of finite
dimension, and set $A=\|f\|_1$. Translate the whole dyadic grid by one vector.
We take the cubes to be half open and denote by $\cD_j$ the level of side $2^{-j}$.
For each cube $Q$ write $\ell(Q)$ for its side length and define
$$
v_Q=\int_Q f,\quad a_Q=|v_Q|,\quad
d_Q=\sum_{R\text{ child of }Q}a_R-a_Q .
$$
The triangle inequality gives $d_Q\ge0$. Between levels $i$ and $j>i$ we have
$$
\sum_{h=i}^{j-1}\sum_{Q\in\cD_h} d_Q
=\sum_{Q\in\cD_j}a_Q-\sum_{Q\in\cD_i}a_Q\le A .
$$
Thus $\sum_Qd_Q\le A$. Write $[Q:R]=\log_2(\ell(Q)/\ell(R))$ for $R\subseteq Q$,
and take sums involving $[Q:R]$ only over such descendants. We use the weighted error
\begin{equation}\label{eq:e}
e_Q=\sum_{R\subseteq Q}2^{-[Q:R]}d_R,\quad
\sum_Q e_Q\le2A .
\end{equation}
Indeed each increment has total weight two over its ancestors.
The identity
\begin{equation}\label{eq:mass}
\sum_{[Q:R]=h}a_R=a_Q+\sum_{[Q:R]<h}d_R
\end{equation}
will be used also when $f$ has cancellations inside the cubes.

\begin{lemma}\label{lem:lip}
Let $\psi$ be Lipschitz on $Q$ and let $z_R$ be the center of $R$.
For any integer $L\ge0$,
\begin{equation}\label{eq:lip}
\left|\int_Q\Pair f\psi-\sum_{[Q:R]=L}\Pair{v_R}{\psi(z_R)}\right|
\le C_d\ell(Q)\Lip_Q(\psi)(2^{-L}a_Q+e_Q).
\end{equation}
\end{lemma}

\begin{proof}
Write $S_h$ for the center sum at depth $h$. Replacing a parent integral by the
sum over its children gives
$$
|S_{h+1}-S_h|\le C_d2^{-h}\ell(Q)\Lip_Q(\psi)\sum_{[Q:R]=h+1}a_R.
$$
In the sum over $h\ge L$, the term $a_Q$ in \eqref{eq:mass} receives weight
$2^{1-L}$. Each $d_R$ at depth $i$ receives weight
$\sum_{h\ge\max(i,L)}2^{-h}\le2^{1-i}$. Since the center values on the partition
converge uniformly to $\psi$, we may pass to the limit against $f\in L^1$.
\end{proof}

\subsection{Detecting concentration away from the boundary}

Choose $0<\tau<1/8$ and $L\in\N$. A descendant $R$ at depth $L$
is interior if $\dist(z_R,\partial Q)\ge\tau\ell(Q)$.
For each interior $R$ and each coordinate vector of $E$ take a smooth
test $\psi$ supported in the interior of $Q$ with that value at $z_R$.
Assume
\begin{equation}\label{eq:tests}
\|\psi\|_\infty\le C_0,\quad \ell(Q)\Lip(\psi)\le D .
\end{equation}
We keep $C_0$ fixed, allow $D\ge1$ to increase and choose $L$ last. Choose the tests
by translations and dilations of fixed functions for each relative position, so all
quantities below depend measurably on the translation. Let
$b_Q=\max_{\psi}|\Pair f\psi|$, with $b_Q=0$ for an empty list.

\begin{lemma}\label{lem:detect}
There are $\alpha>0$, $0<\theta<1$ and $C$ depending only on
$d,\dim E,C_0$ with the following property. If $2^{-L}D$ is sufficiently
small in terms of these data, let
$$
\cS=\{Q:a_Q>0,\ b_Q\ge\alpha a_Q\}.
$$
The mass of each interior descendant at depth $L$ can be written
\begin{equation}\label{eq:split}
a_R=w_R a_Q+z'_R,\quad
0\le w_R\le\theta,\quad \sum_R w_R\le1,\quad z'_R\ge0,
\quad \sum_R z'_R\le a_Q\ind_{\cS}(Q)+C_L e_Q .
\end{equation}
The sums run over interior descendants. We allow $C_L$ to depend on $D$.
\end{lemma}

\begin{proof}
Test a coordinate of $v_R$ of modulus at least $c a_R$ with
$c=(\dim E)^{-1/2}$. By \eqref{eq:mass} and \eqref{eq:lip},
$$
c a_R\le b_Q+C_0(a_Q+2^Le_Q-a_R)
+C_dD(2^{-L}a_Q+e_Q).
$$
Choose $\alpha=c/4$ and require $C_dD2^{-L}\le c/4$. For $Q\notin\cS$ with
$a_Q>0$ we then obtain
$$
a_R\le\theta a_Q+C'_Le_Q,\quad
\theta=\frac{C_0+c/2}{C_0+c}<1,\quad C'_L=\frac{C_0 2^L+C_dD}{C_0+c}.
$$
Truncate the interior masses at $\theta a_Q$, at a total cost of at most
$2^{Ld}C'_Le_Q$. If their sum still exceeds $a_Q$, reduce them proportionally
to total $a_Q$. By \eqref{eq:mass} this costs at most $2^Le_Q$ more.
Write the retained masses as $w_Ra_Q$. For $Q\in\cS$ or $a_Q=0$ take all
$w_R=0$ and use $\sum_Ra_R\le a_Q+2^Le_Q$.
\end{proof}

\subsection{Averaging over translates}

Work on a finite interval of levels $J=[j_0,j_1]\cap\Z$. Choose a
translation uniformly modulo $2^{-j_0}$ in each coordinate. Given the
grid at level $j+L$, the location of each of its cubes within the
ancestor of level $j$ is uniform among the $2^{Ld}$ possibilities.
Thus for any nonnegative weights determined by the fine grid, the
conditional expected sum on the noninterior cubes is at most
$\eta=C_d(\tau+2^{-L})$ times the full sum. This follows by first
fixing the translation modulo $2^{-j-L}$. No independence between
different cubes is required.

Set $m_j=(\sum_{Q\in\cD_j} a_Q^r)^{1/r}$ and
$T_J=\sum_{j\in J}m_j^r$. Cube sums indexed by $J$ below use only
these levels. For $\tau$ sufficiently small and $L$ sufficiently large,
\begin{equation}\label{eq:energy}
\E T_J\le C\E\sum_{Q\in\cS,\ j(Q)\in J}a_Q^r+C_L A^r ,
\end{equation}
where $j(Q)$ is the level of $Q$ and $C$ is independent of $D,\tau,L$.
To prove this, note that $\sum_R w_R^r\le\theta^{r-1}$. Choose $\beta>0$ so that
$\gamma=(1+\beta)\theta^{r-1}<1$. The inequality
$(u+v)^r\le(1+\beta)u^r+C_\beta v^r$ and \eqref{eq:split} give
$$
\sum_{R\ {\rm interior}}a_R^r
\le\gamma a_Q^r+C a_Q^r\ind_{\cS}(Q)+C_Le_Q^r .
$$
Here $C$ depends on $r$ and $\theta$ but is independent of $D,\tau,L$.
Sum over $Q$ with $j(Q),j(Q)+L\in J$. The first $L$ levels cost at most $LA^r$,
the omitted boundary cubes contribute at most $\eta\E T_J$ after averaging,
and $\sum_Q e_Q^r\le (2A)^r$. Since $T_J\le |J|A^r$, we can absorb
$(\gamma+\eta)\E T_J$ once $\eta<(1-\gamma)/2$. This choice fixes an
upper bound on $\tau$ and a lower bound on $L$. We can subsequently increase
$D$ and then $L$ without changing the coefficient of the selected sum.

\subsection{Summing over arbitrary subfamilies}

Set
$$
h_Q=|Q|^{-1/r}a_Q,\quad
H_j=\sum_{Q\in\cD_j}h_Q\ind_Q,\quad
V_*=\sum_R |R|^{-1/r}d_R\ind_R .
$$
We have $\|V_*\|_r\le A$. For any cube $Q$,
\begin{equation}\label{eq:local}
\sum_{R\subseteq Q}|R|h_R
\le C\left(|Q|h_Q+\int_Q V_*\right).
\end{equation}
In fact the contribution from depth $i$ in \eqref{eq:mass} is
multiplied by $|Q|^{1/p}2^{-id/p}$. Each increment $d_R$ then occurs
with total weight at most $C|R|^{1/p}$.

\begin{lemma}\label{lem:stack}
For any subfamily $\cA$ of the cubes,
$$
\left\|\sum_{Q\in\cA}h_Q\ind_Q\right\|_r
\le C\left(\left\|\sup_{Q\in\cA}h_Q\ind_Q\right\|_r+A\right).
$$
\end{lemma}

\begin{proof}
For a finite subfamily set $H_*=\sup_{Q\in\cA}h_Q\ind_Q$.
For $g\ge0$ in $L^p$ and $\lambda>0$, group the cubes of $\cA$ with
$\av_Q g>\lambda$ below their maximal members. By \eqref{eq:local},
$$
\sum_{Q\in\cA:\,\av_Qg>\lambda}|Q|h_Q
\lesssim\int_{\{\cM g>\lambda\}}(H_*+V_*).
$$
Integrating in $\lambda$ by Tonelli's theorem, we obtain
$$
\int g\sum_{Q\in\cA} h_Q\ind_Q
\lesssim \int(\cM g)(H_*+V_*)\lesssim \|g\|_p(\|H_*\|_r+A).
$$
Duality gives the conclusion for finite families. Increasing finite subfamilies
and monotone convergence give the general case.
\end{proof}

\section{Estimates with a projection error}\label{sec:graph}
\subsection{The projection and the tests}

On $\ell$-forms, $1\le\ell<d$, let $P$ have symbol
$$
P(\xi)=|\xi|^{-2}\xi\wedge\iota_\xi ,
\quad \xi\ne0 ,
$$
where $\iota_\xi$ is contraction with $\xi$. The identity
$\iota_\xi(\xi\wedge v)+\xi\wedge\iota_\xi v=|\xi|^2v$
shows that $P(\xi)$ is the orthogonal projection onto $\ker(\xi\wedge\,\cdot\,)$.
The next estimate measures the full field by a sum in frequency, with only a supremum
for the projected part. The Besov counterpart keeps the same sequence norm.

\begin{theorem}\label{th:graph}
For $f\in\cS_0$ with values in $\ell$-forms,
\begin{align}
\|f\|_{\F^{-s}_{r,1}}&\lesssim
\|f\|_1+\|P f\|_{\F^{-s}_{r,\infty}},\label{eq:graph}\\
\|f\|_{\B^{-s}_{r,t}}&\lesssim
\|f\|_1+\|P f\|_{\B^{-s}_{r,t}},
\quad 1\le t\le\infty .\label{eq:bes}
\end{align}
\end{theorem}

To construct the tests of Section~\ref{sec:tree}, let $v$ be a basis form and $R$
an interior descendant of $Q$. The form $\iota_{x-z_R}v/\ell$ has exterior derivative
$v$, as follows by differentiating each of the $\ell$ coordinate terms. Multiply the
primitive by a cutoff on the ball $B(z_R,\tau\ell(Q)/2)$ equal to one on the concentric
half ball, and take the exterior derivative. The resulting form $\psi$ equals $v$
at $z_R$. When the derivative hits the cutoff, the linear factor cancels the inverse
radius. Hence $\|\psi\|_\infty\le C_0$ independently of $\tau$, and
$\ell(Q)^m\|\nabla^m\psi\|_\infty\lesssim_m\tau^{-m}$ for $m\ge1$.
In particular $\psi$ is exact and $P\psi=\psi$. The even, symmetric symbol gives
$\Pair f\psi=\Pair{P f}\psi$.

For any such test at level $j$ and $x\in Q$ we have
\begin{equation}\label{eq:analysis}
|Q|^{-1/r}|\Pair{P f}\psi|
\lesssim_\tau \sum_i 2^{-c|i-j|}
\cM(2^{-is}|\Delta_i P f|)(x)
\end{equation}
with $c>0$. To see this insert $\widetilde\Delta_i$ on the test.
If $i\ge j$ its absolute value after filtering is bounded by
$$
C_{\tau,N}2^{-N(i-j)}(1+2^j|y-z_Q|)^{-d-2},
$$
where $N>s$ can be arbitrarily large by smoothness and annular
cancellation. For $i<j$ the corresponding bound is
$C 2^{d(i-j)}(1+2^i|y-z_Q|)^{-d-2}$ by the kernel estimate.
On integrating against $|\Delta_iPf|$, the two bounds yield, respectively,
$2^{-jd}2^{-N(i-j)}$ and $2^{-jd}$ times the maximal function evaluated anywhere
in $Q$. Indeed in each case the decay occurs at a radius at least $\ell(Q)$.
Multiplication by $|Q|^{-1/r}2^{is}$ leaves $2^{-(N-s)(i-j)}$ for $i\ge j$
and $2^{-s(j-i)}$ for $i<j$.

\subsection{Reconstruction from the vector integrals}

Set $W_j=\sum_{Q\in\cD_j}|Q|^{-1/r}e_Q\ind_Q$ and
$K_j(x)=2^{jd}(1+2^j|x|)^{-d-2}$. Applying \eqref{eq:lip} at depth
zero to the convolution kernel on each cube yields
\begin{equation}\label{eq:synthesis}
2^{-js}|\Delta_j f|\lesssim K_j*(H_j+W_j).
\end{equation}
Indeed, both the supremum of the kernel on $Q$ and its Lipschitz
constant there times $\ell(Q)$ are at most $C K_j(x-z_Q)$.
The normalization follows from $|Q|^{1-1/r}=2^{-js}$. In particular
$\sum_j\|W_j\|_r\le2A$. Summing \eqref{eq:synthesis} over $J$ and
testing against $g\ge0$ in the unit ball of $L^p$, we can bound all
the $K_j*g$ by $C\cM g$. Thus Lemma~\ref{lem:stack} gives
\begin{equation}\label{eq:recover}
\left\|\sum_{j\in J}2^{-js}|\Delta_j f|\right\|_r
\lesssim\left\|\sum_{j\in J}H_j\right\|_r+A
\lesssim T_J^{1/r}+A.
\end{equation}

\begin{proof}[Proof of \eqref{eq:graph}]
For $Q\in\cS$ we have $a_Q\le b_Q/\alpha$. By \eqref{eq:analysis},
$$
\sup_{Q\in\cS}h_Q\ind_Q
\lesssim \cM\left(\sup_i 2^{-is}|\Delta_i P f|\right).
$$
Here $\tau$ and $L$ are fixed. Hence
$$
\sum_{Q\in\cS} a_Q^r
\le\left\|\sum_{Q\in\cS}h_Q\ind_Q\right\|_r^r
\lesssim \|P f\|_{\F^{-s}_{r,\infty}}^r+A^r
$$
by Lemma~\ref{lem:stack}. Now take the $r$th moment of
\eqref{eq:recover} over translations and apply \eqref{eq:energy}.
The left side of \eqref{eq:recover} does not depend on the grid. Since all constants
are independent of $J$, we obtain \eqref{eq:graph} by exhausting $\Z$.
\end{proof}

\subsection{Besov norms}

\begin{proof}[Proof of \eqref{eq:bes}]
Let $B_j=(\sum_{Q\in\cD_j} b_Q^r)^{1/r}$ and
$E_j=(\sum_{Q\in\cD_j} e_Q^r)^{1/r}$. Write $c_{j+L}$ for the
$\ell^r$ norm of the masses of the noninterior cubes at that level.
Equation \eqref{eq:split} gives
\begin{equation}\label{eq:recur}
m_{j+L}\le\theta^{1-1/r}m_j+\alpha^{-1}B_j+C_L E_j+c_{j+L}.
\end{equation}
Also $\sum_j E_j\le2A$. The maximal theorem and \eqref{eq:analysis}
give a grid-independent majorant
$$
B_j\lesssim_\tau\sum_i2^{-c|i-j|}2^{-is}\|\Delta_i P f\|_r .
$$

Given the fine grid at level $j+L$, the ratio $c_{j+L}/m_{j+L}$, set to zero
when the denominator vanishes, lies in $[0,1]$ and has conditional $r$th moment at
most $\eta$. The denominator is known under this conditioning. For $1\le t<\infty$,
the conditional $t$th moment of the ratio is at most $\eta^{\min(1,t/r)}$, by
concavity when $t<r$ and boundedness otherwise. Write
$M_t=(\E\sum_{j\in J}m_j^t)^{1/t}$. Taking the joint norm in \eqref{eq:recur}
over levels and translations yields
$$
M_t\le(\theta^{1-1/r}+\eta^{\min(1/t,1/r)})M_t
+C_\tau\|Pf\|_{\B^{-s}_{r,t}}+(2C_L+L^{1/t})A.
$$
The term $L^{1/t}A$ covers the first $L$ levels. For $t=\infty$ take
$M_\infty=\sup_{j\in J}(\E m_j^r)^{1/r}$, taking the $r$th mean first on each
level. This gives the same bound with boundary coefficient $\eta^{1/r}$ and initial
cost $A$. In either case we choose $\tau$ small enough and then $L$ large enough
to absorb the multiple of $M_t$. Since \eqref{eq:synthesis} gives
$2^{-js}\|\Delta_j f\|_r\lesssim m_j+E_j$ on every grid, the same norms followed
by exhaustion of the levels prove \eqref{eq:bes}.
\end{proof}

\section{Bounded representatives}\label{sec:forms}
\subsection{Analysis and synthesis}

Here are two consequences of the maximal theorem that will also be used for directional
approximation. For $1<m<\infty$ the diagonal map
$(v_j)\mapsto(K_j*v_j)$ is bounded on $L^m(\ell^v)$ for $1\le v\le\infty$.
For $v=\infty$ use $\sup_j K_j*|v_j|\lesssim\cM(\sup_j|v_j|)$. For $v=1$,
test the sum against a nonnegative $L^{m'}$ function and use the same bound
on that function. For the intermediate indices one can argue directly. With
$B=(\sum_j|v_j|^v)^{1/v}$ and $W_j=|v_j|^v B^{1-v}$, interpreted as zero where
$B=0$, H\"older's inequality gives
$$
\left(\sum_j(K_j*|v_j|)^v\right)^{1/v}
\le \left(\sum_j K_j*W_j\right)^{1/v}(\sup_jK_j*B)^{1-1/v}.
$$
Since $\sum_j W_j=B$, the two endpoint bounds suffice. In $\ell^v(L^m)$ one
uses Young's inequality on each component.

Consequently, for smooth degree-zero multipliers $P_0$ away from the origin and
real $\beta$,
$$
\left\|P_0\sum_j2^{-j\beta}\Delta_j^*v_j\right\|_{\F^\beta_{m,v}}
\lesssim\|(v_j)\|_{L^m(\ell^v)} .
$$
Indeed $\Delta_iP_0\Delta_j^*$ vanishes unless $|i-j|$ is bounded, and in that
range its kernel is bounded by $C K_j$ by dilation and integration by parts.
The same bound holds in Besov norms with the order of the two norms reversed.
These estimates apply first to finite sums. For an identity tested on $\cS_0$
each output annulus still involves only finitely many terms, so the bounds hold
by increasing the finite set of output annuli. Replacing the cutoffs by enlarged
ones in the analysis norms is justified by the identical finite overlap estimate.

\subsection{Duality at the endpoints}

\begin{proof}[Proof of Theorem~\ref{th:forms}]
For $U\in\F^s_{p,\infty}$ and $f\in\cS_0$, the annular partition and
\eqref{eq:graph} give
\begin{equation}\label{eq:duality}
|\Pair Uf|\lesssim\|U\|_{\F^s_{p,\infty}}
\left(\|f\|_1+\|(2^{-js}\Delta_jP f)_j\|_{L^r(\ell^\infty)}\right).
\end{equation}
Pair $\Delta_jU$ with $\widetilde\Delta_j f$ and sum. The pointwise sequence
pairing is bounded by the product of the supremum for $U$ and the sum for $f$,
and the preceding bounds allow the enlarged cutoffs in that sum.

Apply Hahn--Banach to the functional on the image of
$$
f\longmapsto (f,(2^{-js}\Delta_jP f)_j)
\quad\text{in }L^1\oplus L^r(c_0).
$$
The sequence is finitely supported for each test, so the indicated
space suffices. The extension on $L^1$ gives $Y\in L^\infty$. For its second component take the
$L^p$ densities $v_j$ of the coordinate functionals. For each finite set $I\subset\Z$
and $w\ge0$ in $L^r$, use on $I$ the entries $w\overline{v_j}/|v_j|$, with value zero
at zeros, and set all other entries to zero. This gives
$$
\int w\sum_{j\in I}|v_j|\lesssim\|w\|_r\|U\|_{\F^s_{p,\infty}}.
$$
By duality and monotone convergence, $\|Y\|_\infty+\|v\|_{L^p(\ell^1)}
\lesssim\|U\|_{\F^s_{p,\infty}}$. The extension therefore yields on $\cS_0$
$$
V=U-Y=P\sum_j2^{-js}\Delta_j^*v_j .
$$
Since $V$ is already a tempered distribution, the synthesis bound gives
$\|V\|_{\F^s_{p,1}}\lesssim\|v\|_{L^p(\ell^1)}$. The symbol of $\dd P$ is zero,
so $\dd V=0$ modulo polynomials. This proves \eqref{eq:strong} in the homogeneous
spaces.

For the Besov case use \eqref{eq:bes} with $t=q'$. For finite $t$
the graph space for the second component is $\ell^t(L^r)$, including
$t=1$. For $t=\infty$ use $c_0(L^r)$. The dual sequence is in
$\ell^q(L^p)$ in each case. The same synthesis, now by Young's
inequality on each annulus, proves the decomposition with both positive
norms taken in $\B^s_{p,q}$.

To obtain the bound in \eqref{eq:forms} set $U_0=(I-P)U$.
The complementary projection has symbol $|\xi|^{-2}\iota_\xi(\xi\wedge\,\cdot\,)$.
Hence $\dd U_0=\dd U$ and
\begin{equation}\label{eq:coexact}
\|U_0\|_{X^s}\lesssim\|\dd U\|_{X^{s-1}} .
\end{equation}
In fact the symbol acting on $\dd U$ is $(2\pi i|\xi|^2)^{-1}\iota_\xi$, whose
localized kernel at scale $j$ is bounded by $C2^{-j}K_j$. Apply the decomposition
to $U_0$. In the Triebel--Lizorkin case we have
$$
\|Y\|_{X^s}\le\|U_0\|_{X^s}+\|V\|_{\F^s_{p,1}},\quad
\|Y\|_\infty+\|V\|_{\F^s_{p,1}}\lesssim\|U_0\|_{\F^s_{p,\infty}}\le C\|U_0\|_{X^s}.
$$
In the Besov case the corresponding bounds are
$$
\|Y\|_{X^s}\le\|U_0\|_{X^s}+\|V\|_{X^s},\quad
\|Y\|_\infty+\|V\|_{X^s}\lesssim\|U_0\|_{X^s}.
$$
In each case $Y=U_0-V$ is the bounded representative giving both estimates.
\end{proof}

\subsection{Representatives and low frequencies}

For clarity, every critical space just used embeds in $\B^s_{p,\infty}$.
For $W$ in the latter space take the representative
$$
\sum_{j<0}\left(\Delta_j W(x)-\Delta_j W(0)\right)
+\sum_{j\ge0}\Delta_j W(x).
$$
The first series converges locally uniformly since
$\|\nabla\Delta_j W\|_\infty\lesssim2^j\|W\|_{\B^s_{p,\infty}}$.
The second converges in $L^p$. On a cube of side $2^{-J}$, split at
$J$ instead. The low frequency oscillation and the mean absolute
value of the high frequencies are bounded by the two geometric sums
with terms $2^{j-J}$ for $j<J$ and $2^{(J-j)s}$ for $j\ge J$.
This gives a BMO representative, unique up to constants. A polynomial
which equals the exterior derivative of a BMO field must vanish.
Indeed, testing against a smooth compactly supported approximate
identity at radius $R$ gives $O(1/R)$ by subtracting a local mean.
For each such $R$ the convolution of a nonconstant polynomial with an integral-one
cutoff is an unbounded polynomial of the same degree. A constant satisfies the estimate
only if it is zero, by letting $R$ tend to infinity. Thus all derivative identities
above hold in distributions. In \eqref{eq:strong} we can take $V=U-Y$ for any
fixed BMO representative of $U$.

For the inhomogeneous version, the full norm of $U$ controls the homogeneous norm.
Indeed $s>0$, so the negative levels cost at most
$C\sum_{j<0}2^{js}\|U\|_p$ and the inhomogeneous norm controls $\|U\|_p$ by summing
the frequency pieces. Choose a smooth compactly supported multiplier $\chi$ that
equals one near zero. Replace the homogeneous output by
$$
\chi(D)U+(I-\chi(D))Y .
$$
The first term is bounded in $X^s$ and in $L^\infty$ by the full input norm,
using the fixed frequency support. On the second term convolution gives the supremum
bound, and the multiplier removes the low frequencies so that its inhomogeneous norm
is controlled by the homogeneous norm of $Y$. The exterior derivative is still $\dd U$.

\subsection{Restriction to bounded domains}

We record what follows for the bounded-domain question in
\cite[Open Problem~1.5]{BRWY} when the spaces have the usual
restriction norms. There is no boundary condition in this consequence.

\begin{corollary}\label{cor:domain}
Let $\Omega$ be a bounded Lipschitz domain. In the notation of
Theorem~\ref{th:forms}, use the inhomogeneous spaces $F^\alpha_{p,q}$
or $B^\alpha_{p,q}$ on $\Omega$ with the quotient norm of restrictions
from $\R^d$ at orders $s$ and $s-1$. Then \eqref{eq:forms} holds on
$\Omega$ with these norms and a constant allowed to depend on $\Omega$.
\end{corollary}

\begin{proof}
Write $X^\alpha(\Omega)$ for the indicated restriction space. We need closed range for
$$
\dd:X^s(\Omega;\Lambda^\ell)\longrightarrow X^{s-1}(\Omega;\Lambda^{\ell+1}).
$$
This is the unrestricted complex of Costabel and McIntosh
\cite[Theorem~4.9(a) and Remark~4.12]{CM}, at degree $\ell+1$ and order $s-1$.
We include the argument for this consequence of their regularized Poincar\'e formula,
in particular for the endpoint values of $q$.

Cover $\overline\Omega$ by finitely many patches whose intersections with $\Omega$
are star-shaped with respect to balls. In a Lipschitz graph chart $x_d>g(x')$,
one may use a cylinder with a sufficiently small base and take a ball near its top
such that $y_d>g(x')+\Lip(g)|x'-y'|$ for all base points $x'$ and every point $y$
of the ball. The Lipschitz inequality keeps all the relevant segments above the
graph. Interior patches can be balls. On each patch choose $\phi$ smooth with
compact support in the corresponding ball and integral one. For $m\ge1$ let
$$
R_m u(x)=\int\phi(y)\int_0^1 t^{m-1}
\iota_{x-y}u(y+t(x-y))\,dt\,dy .
$$
For smooth forms $\dd R_m+R_{m+1}\dd=I$. Indeed the two integrands together
differentiate $t^m u(y+t(x-y))$ in $t$, by the identity for contraction and
exterior multiplication. At top degree the second term is zero. Against a test
supported in the patch inside $\Omega$ the transposed operator gives a smooth
test supported on the compact union of the corresponding segments inside $\Omega$.
To see smoothness change variables in $y$ for $t\le1/2$ and in $x$ otherwise.
The same identity therefore holds for distributions on the patch.

For a smooth cutoff $\eta$ compactly supported in the patch, $\eta R_m$ maps
$X^{s-1}$ to $X^s$ on the full space. We give details of the estimate. Its symbol is
$$
a(x,\xi)=\eta(x)\int_0^1 t^{m-1}\int\phi(x-w)\iota_w
e^{-2\pi i(1-t)w\cdot\xi}\,dw\,dt .
$$
After $\beta$ derivatives in $\xi$, integration by parts in $w$ gives
$$
|\partial_x^\gamma\partial_\xi^\beta a(x,\xi)|
\lesssim_{\gamma,\beta,N}\int_0^1(1-t)^{|\beta|}
(1+(1-t)|\xi|)^{-N}\,dt\lesssim_{\gamma,\beta}(1+|\xi|)^{-1-|\beta|}
$$
for $N>1+|\beta|$. Denote the inhomogeneous blocks by $D_j$, $j\ge0$.
For any even integer $M>s+1$ these symbol bounds give
$$
|D_i a(x,D)D_j v|\lesssim_M 2^{-j}2^{-M|i-j|}
K_i*K_j*|D_j v| .
$$
In fact, before applying $D_i$, an enlarged cutoff at level $j$ yields a kernel
bounded by $C2^{-j}K_j$ by integration by parts in $\xi$. For $i>j$ factor $M$
derivatives out of $D_i$, at cost $2^{-iM}$. Differentiating the output of the
localized operator costs at most $C2^{jM}$. For $i<j$ the joint kernel is an
integral of
$$
\check{\varphi}_i(x-z)e^{2\pi i(z-y)\cdot\xi}a(z,\xi)\widetilde\varphi_j(\xi)
$$
in $z,\xi$, where $\varphi_i$ is the symbol of $D_i$ and $\widetilde\varphi_j$
is the enlarged cutoff. Transfer $(-\Delta_z)^{M/2}$ from the exponential to the
other factors, dividing by $(2\pi|\xi|)^M$. This costs $C2^{iM}2^{-jM}$
before the same integration by parts in $\xi$. The case $i=0$ uses the fixed
low frequency kernel. After weighting, the factor
$2^{(i-j)s-M|i-j|}$ is summable in $i-j$. The diagonal convolution bounds of
this section apply before and after the sequence convolution. This proves the
mapping property, also for infinite fine index by convergence of the input
expansion in distributions and Fatou's lemma on the output blocks. Here the
operator acts continuously on distributions locally by the transpose formula
above. Taking extensions gives the corresponding restriction bound.

Let $\eta_\nu$ be a partition of unity on a neighborhood of $\overline\Omega$
subordinate to these patches, and set $m=\ell+1$. On the closed subspace
$Z=\ker\dd\subset X^{s-1}(\Omega;\Lambda^m)$ we now have
$$
\dd\sum_\nu\eta_\nu R_{m,\nu}u
=u+\sum_\nu\dd\eta_\nu\wedge R_{m,\nu}u = (I+K)u .
$$
The second sum takes values in $Z$ and is compact there. Indeed on bounded sets
we may choose bounded extensions of the input, so its terms have extensions
bounded in $X^s$ with fixed compact support. Such a set is relatively compact
in $X^{s-1}$. The tail above level $J$ in the latter norm is bounded by
$C2^{-J}$ times the former norm. Each fixed block is relatively compact in
$L^p$ by the uniform $L^p$ bound on the inputs, their common compact support and
the Schwartz kernel of the block. Thus $(I+K)Z$ is closed of finite codimension
in $Z$ by the Fredholm theorem. The range in question lies between this subspace
and $Z$, so it is closed as well.

By the open mapping theorem on the quotient by the kernel, there exists
$W\in X^s(\Omega)$ with $\dd W=\dd U$ and
$\|W\|_{X^s(\Omega)}\le C_\Omega\|\dd U\|_{X^{s-1}(\Omega)}$.
Extend $W$ with norm at most twice its quotient norm, taking the zero extension
when $W=0$. Apply the full-space inhomogeneous conclusion and restrict the
bounded representative to $\Omega$.
\end{proof}

The same reduction applies to any previously known full-space range.
It does not prescribe the trace of the representative on the boundary.

\section{The directional obstruction}\label{sec:negative}
\subsection{A dual formulation}

Let $X,Z$ be as in Theorem~\ref{th:direction}, and set $t=q'$.
For $f,g,h_i\in\cS_0$ satisfying
\begin{equation}\label{eq:decomp}
f=g+\sum_{i\le k}\partial_i h_i
\end{equation}
write
$$
A=\|f\|_1,\quad G=\|g\|_{\F^{-s}_{r,t}},\quad
H=\sum_{i\le k}\|h_i\|_{\F^{1-s}_{r,t}}.
$$

\begin{lemma}\label{lem:dual}
Property \eqref{eq:direction} is equivalent to the following estimate
for every $\delta>0$ with a finite constant $C_\delta$,
\begin{equation}\label{eq:dual}
\|f\|_{\F^{-s}_{r,t}}
\le C_\delta(A+G)+\delta H
\quad\text{under \eqref{eq:decomp}} .
\end{equation}
\end{lemma}

\begin{proof}
For $v\in\F^\beta_{p,q}$ and $w\in\cS_0$ we have
$$
|\Pair vw|\lesssim\|v\|_{\F^\beta_{p,q}}\|w\|_{\F^{-\beta}_{r,t}}
$$
by the annular pairing in Section~\ref{sec:forms}. The supremum over the unit
ball in $v$ controls the second norm up to a constant. Indeed one can take
$v=\sum_j2^{-j\beta}\Delta_j^*v_j$ for a finite sequence of smooth compactly
supported $v_j$ in the unit ball of $L^p(\ell^q)$. The synthesis estimate bounds
$v$, and the supremum over these sequences recovers the $L^r(\ell^t)$ norm.

If \eqref{eq:direction} holds, set $V=u-Y$ and use
$$
\Pair uf=\Pair Yf+\Pair Vg-\sum_{i\le k}\Pair{\partial_i V}{h_i}.
$$
The three terms are bounded in sum by
$C\|u\|_X((1+C_\epsilon)(A+G)+\epsilon H)$. Taking the supremum in $u$
and adjusting $\epsilon$ gives \eqref{eq:dual}.

Conversely, for fixed $u$ extend $\Pair uf$ from the tuples satisfying
\eqref{eq:decomp} by Hahn--Banach. Use as coordinates $f$ in $L^1$,
$(2^{-js}\Delta_jg)_j$ in $L^r(\ell^t)$ and $(2^{j(1-s)}\Delta_j h_i)_j$
in $k$ copies of the latter space, with the weighted sum norm of
\eqref{eq:dual}. The dual densities and the synthesis estimate give
a bounded $Y$ and distributions $V,W_i$ modulo polynomials such that
$$
\begin{aligned}
\Pair uf&=\Pair Yf+\Pair Vg+\sum_{i\le k}\Pair{W_i}{h_i},\\
\|Y\|_\infty+\|V\|_X&\lesssim C_\delta\|u\|_X,\quad
\max_i\|W_i\|_Z\lesssim\delta\|u\|_X .
\end{aligned}
$$
More explicitly the synthesized distributions are tested first on $\cS_0$.
Taking $h_i=0$ for all $i$ identifies $V$ with $u-Y$. Taking $g=0$ and varying
one $h_i$ identifies $W_i$ with $-\partial_iV$. These identities themselves
supply tempered representatives. Hence $Y=u-V$ belongs to $X$, and choosing
$\delta$ with $Ck\delta\le\epsilon$ gives \eqref{eq:direction}.
\end{proof}

\subsection{An obstruction from the horizontal potential}

Suppose $p<k<d$ and write $x=(x',x'')\in\R^k\times\R^{d-k}$.
Take a real even smooth compactly supported $\chi$ equal to one
near zero and set
$$
\widehat f_N(\xi)=\chi(2^{-N}\xi)-\chi(\xi).
$$
Then $\|f_N\|_1\lesssim1$ while
\begin{equation}\label{eq:lower}
\|f_N\|_{\F^{-s}_{r,t}}\gtrsim N^{1/r}
\end{equation}
for large $N$. On $N-O(1)$ intermediate levels the filtered input is
exactly the dilated annular kernel. Choose a physical annulus of radii
ratio less than two where the kernel has positive $L^r$ mass.
Its dilates are disjoint. On each use the corresponding single
term in the sequence norm, noting that $d-s=d/r$.

Set
$$
\widehat h_{i,N}(\xi)=\frac{\xi_i}{2\pi i|\xi'|^2}
\widehat f_N(\xi),\quad i\le k .
$$
The symbol is locally integrable since $k\ge2$. The sum of the first
$k$ derivatives is $f_N$. We show
\begin{equation}\label{eq:inverse}
\|h_{i,N}\|_{\F^{1-s}_{r,t}}\lesssim (N+1)^{1/r}.
\end{equation}
There are at most $N+O(1)$ nonzero dyadic pieces. Each
$2^{j(1-s)}\Delta_j h_{i,N}$ has the form $2^{jd/r}v_j(2^jx)$ with
$$
|v_j(x)|\le C_M(1+|x'|)^{1-k}(1+|x''|)^{-M}
\quad(M\ge1).
$$
Indeed, in the rescaled annulus split $|\xi'|\sim 2^{-l}$ for $l$
bounded below. Rescaling the first $k$ variables and integrating by parts
to order $N_0>\max(M,k-1)$ in those variables and to order $M$ in the others
gives the bound
$C_{M,N_0}2^{-(k-1)l}(1+2^{-l}|x'|)^{-N_0}(1+|x''|)^{-M}$.
Summation gives the displayed estimate, uniformly also at the two ends
of the frequency interval.

Let $e_m$ be the $L^r$ norm of the envelope on
$2^m\le|x|<2^{m+1}$. We have $e_m\lesssim 2^{md/r}$ for $m<0$. For $m\ge0$,
separate $|x'|\ge 2^{m-1}$ and $|x''|\ge 2^{m-1}$. Since
$(k-1)r-k=(k-p)/(p-1)>0$, integration in the complementary variables gives
$$
e_m\lesssim 2^{m(k/r+1-k)}+2^{m((d-k)/r-M)} .
$$
Thus $(e_m)\in\ell^1$ for large $M$. On each physical annulus bound the sequence
norm by the sum over the active levels $J_N$. Its $L^r$ norm there is bounded by
$C\sum_{j\in J_N} e_{m+j}$. Taking the $\ell^r$ norm in $m$ and applying Young's
inequality proves \eqref{eq:inverse}.

For fixed $N$ remove a neighborhood of $\xi'=0$ by multiplying all
$\widehat h_{i,N}$ by $1-\chi_0(2^L\xi')$, with a smooth compactly
supported $\chi_0$ equal to one near zero. Keep $f_N$ fixed and define
$\widehat g(\xi)=\chi_0(2^L\xi')\widehat f_N(\xi)$. These are admissible tests
in \eqref{eq:decomp}.
The removed low frequency multiplier in $x'$ tends strongly to zero on $L^r$.
On products of test functions, Young's inequality in $x'$ gives the factor
$\|2^{-Lk}\check\chi_0(2^{-L}\,\cdot\,)\|_r=2^{-Lk/p}\|\check\chi_0\|_r$ against
the $L^1$ norm of the horizontal input. Uniform $L^r$ boundedness and density
give the assertion. For fixed $N$ there are only finitely many annuli, and
their components are in $L^r$ by the preceding estimates. Hence $G\to0$ and
the truncated potentials converge in the indicated norm. Thus
\eqref{eq:dual} would imply
$cN^{1/r}\le C_\delta C+C'\delta(N+1)^{1/r}$. Choosing $\delta$ small
and then $N$ large gives a contradiction.

\section{Approximation in the admissible directions}\label{sec:critical}
\subsection{Cutoffs in the two sets of variables}

Suppose $1\le k\le p$ and $k<d$. We prove \eqref{eq:dual}. For $k<p$ the desired
approximation also follows independently from \cite[Theorem~1.1]{BRWY}.
The construction below exhibits the change in the cutoff at $k=p$.
The derivatives we want to make small act on $x'\in\R^k$. We use the remaining
variables $x''\in\R^{d-k}$ to control the low frequencies.

Choose $0\le\phi\le1$ smooth on $\R^k$, equal to one on the unit ball and zero
outside the ball of radius two. For integers $b\ge1$ set
$$
\Phi_b(y)=
\begin{cases}
\phi(2^{-b}y),&k<p,\\
b^{-1}\displaystyle\sum_{m=0}^{b-1}\phi(2^{-m}y),&k=p.
\end{cases}
$$
For every integer $a\ge1$ this gives
\begin{equation}\label{eq:capacity}
\|\nabla^a\Phi_b\|_p\le C_a b^{-1/r}.
\end{equation}
Indeed for $k<p$ the norm is bounded by $C_a2^{-b(a-k/p)}$.
For $k=p$ the differentiated terms have disjoint annular interiors. The $p$th
power of the norm is at most
$C_a b^{-p}\sum_{m=0}^{b-1}2^{mp(1-a)}\le C_a b^{1-p}$.
Choose integers $N_0,M$ such that
$$
N_0\min(1,p-1)>d+2,\quad M>N_0+2d+2s+10 .
$$
In $\R^{d-k}$ choose $\zeta=\partial_1^M\zeta_0$ with
$\zeta_0\in C^\infty_c$ and $\zeta(0)=1$, by multiplying a monomial by a cutoff
before differentiation. All moments of $\zeta$ of degree less than $M$ vanish.

For an interior descendant centered at $z$ of a cube $Q\in\cD_j$ use
\begin{equation}\label{eq:psi}
\psi_{Q,z}(x)=\Phi_b((x'-z')/\rho_j)
\zeta((x''-z'')/\rho_j),\quad
\rho_j=2^{-j-b-C_1}.
\end{equation}
Its value at $z$ is one, and its supremum is bounded independently
of $b$. First fix $\tau$ as in \eqref{eq:energy} for this supremum
bound. Then fix $C_1$ to ensure support inside $Q$. The normalized
Lipschitz bound is at most $C2^b$, so take $L=b+C_2$ with $C_2$
large and fixed. The coefficient of the sum over $\cS$ in
\eqref{eq:energy} is independent of $b$.

Fix the grid and a finite interval of levels $J$. Take any finite
subfamily of the selected cubes in $J$. On this subfamily choose a
maximizing test $\psi_Q$ and signs or phases $\omega_Q$ so that,
with $j(Q)$ the level of $Q$,
$$
\Psi_j=\sum_{Q:\,j(Q)=j}\omega_Q a_Q^{r-1}\psi_Q,
\quad \Psi=\sum_{j\in J}\Psi_j,
$$
we have
\begin{equation}\label{eq:detect}
\alpha\sum_{Q\ \mathrm{chosen}}a_Q^r
\le|\Pair f\Psi| .
\end{equation}
We estimate the two terms of \eqref{eq:decomp} by different norms of
this same test. Write $T=T_J$.

\begin{lemma}\label{lem:cutoff}
The tests above satisfy
$$
\|\Psi\|_X\le C_b(T+A^r)^{1/p},\quad
\|\partial_i\Psi\|_Z\le C b^{-\lambda/r}(T+A^r)^{1/p},
\quad 1\le i\le k ,
$$
where $\lambda=\min(1,(1-1/q)/(1-1/p))>0$. The constants are independent
of the grid, the window and the finite subfamily.
\end{lemma}

\subsection{Estimates at a fixed level}

\begin{proof}[Proof of Lemma~\ref{lem:cutoff}]
Fix $1\le i\le k$. Write $u=s-1$, $j_*=j+b+C_1$ and
$$
E_j=\sum_{\nu\in\Z}2^{\nu u}|\Delta_\nu\partial_i\Psi_j|.
$$
We first show that for some $c>0$
\begin{equation}\label{eq:single}
\|2^{\nu u}\Delta_\nu\partial_i\Psi_j\|_p
\le C2^{-c|\nu-j_*|}b^{-1/r}m_j^{r/p}.
\end{equation}
By \eqref{eq:capacity} and the product formula, for integers $a\ge0$,
$$
\|\nabla^a\partial_i\psi_Q\|_p\le C_a\rho_j^{u-a} b^{-1/r}.
$$
The same bound holds if $\zeta$ is replaced by $\zeta_0$. Choose $C_1$ to
accommodate both supports. Since $(r-1)p=r$, disjointness at level $j$ gives
the preceding bounds for $\Psi_j$ and its variant $\Psi_j^0$ with the additional
factor $m_j^{r/p}$. For $\nu>j_*$ take $a$ even and $a>\max(u,0)$ and factor
$a$ derivatives out of the annular multiplier. This gives the factor
$2^{-(a-u)(\nu-j_*)}$. For $\nu\le j_*$ use
$\partial_i\Psi_j=\rho_j^M\partial_{k+1}^M\partial_i\Psi_j^0$
and transfer the $M$ derivatives to the kernel. The factor is then
$2^{(M+u)(\nu-j_*)}$, which decays even for $s\le1$. This proves
\eqref{eq:single}. Thus $\|E_j\|_p\lesssim b^{-1/r}m_j^{r/p}$.
By Young's inequality in the level variable we also have
\begin{equation}\label{eq:pp}
\|\partial_i\Psi\|_{\F^u_{p,p}}\le C b^{-1/r}T^{1/p}.
\end{equation}

For interactions between distant levels we need spatial decay, at the cost of
a larger constant. Write $K_{j,N}(x)=2^{jd}(1+2^j|x|)^{-N}$, so $K_j=K_{j,d+2}$.
We have
\begin{equation}\label{eq:rough}
E_j\le C2^{Cb}K_{j,N_0}*H_j^{r-1}.
\end{equation}
Rescale the parent cube to unit size with center zero. The rescaled test and its
derivatives of any fixed order are bounded by $C2^{Cb}$, where the constants
depend on that order. Its horizontal derivative has all moments of degree less
than $M$ equal to zero. For a relative level $-l$, $l\ge0$, Taylor expansion
of the kernel to order $M-1$ gives for the filtered derivative the bound
$$
C2^{Cb}2^{-l(d+M)}(1+2^{-l}|x|)^{-d-M-2}.
$$
For relative levels $l>0$ the annular multiplier kills all polynomials, giving
$C_N2^{C_Nb}2^{-lN}(1+|x|)^{-N}$ for arbitrary fixed $N$. Indeed one can factor
out sufficiently many derivatives for the uniform bound and use the rapid
kernel decay outside twice the support. After multiplication by $2^{-lu}$
and $2^{lu}$, respectively, summation gives decay $(1+|x|)^{-N_0}$ since
$d+M+u>N_0$. Returning to scale $j$ gives $2^{j(1+u)}=2^{js}$. Hence the
bound from each $Q$ is at most $C2^{Cb}h_Q^{r-1}K_{j,N_0}*\ind_Q$, proving
\eqref{eq:rough}. For $\Psi_j$ itself the two estimates \eqref{eq:single} and
\eqref{eq:rough} hold with $u=s$ and with $C2^{Cb}$ in place of $Cb^{-1/r}$
in \eqref{eq:single}, since $\|\Phi_b\|_p\lesssim 2^{bk/p}$.

\medskip
\noindent\textit{Interactions between levels.}
For $h\ge1$ define
$$
D_{j,h}=\sum_{Q\in\cD_j}|Q|^{-1/r}\ind_Q
\sum_{[Q:R]<h} d_R .
$$
Since each increment appears in $h$ levels and the sum of increments
used at each fixed level is at most $A$,
\begin{equation}\label{eq:increment}
\sum_j\|D_{j,h}\|_r^r\le h A^r,\quad
\av_Q H_{j+h}
=2^{-hd/p}(H_j+D_{j,h})|_Q\quad(Q\in\cD_j).
\end{equation}
The second identity follows from \eqref{eq:mass}.

We use the following consequence of \eqref{eq:rough} for every $p>1$,
$$
E_l^{p-1}\lesssim 2^{Cb}K_l*H_l .
$$
For $p\ge2$ this follows by Jensen's inequality since $(r-1)(p-1)=1$.
For $1<p<2$ expand the convolution as a sum over level $l$ cubes. The term
from $Q$ before taking the power is comparable to
$h_Q^{r-1}(1+2^l|x-z_Q|)^{-N_0}$. By subadditivity of the $(p-1)$st power
and the choice of $N_0$, the sum after taking powers is bounded by
$$
C\sum_{Q\in\cD_l} h_Q(1+2^l|x-z_Q|)^{-d-2}\lesssim K_l*H_l .
$$

Let $l=j+h$, $h>0$. We have $K_j*K_l\lesssim K_j$ by separating the
regions where one displacement is at least half the total displacement and
using the uniform integrals of the kernels. For total displacement at most
$2^{-j}$ use $\|K_j\|_\infty\|K_l\|_1$ instead. Also, $K_j(x-y)$ is comparable
to its average on each level $j$ cube in $y$. Thus we may replace $H_l$
under convolution with $K_j$ by its level $j$ averages at a fixed cost.
Using \eqref{eq:increment}, Young's inequality and H\"older's inequality, we get
$$
\begin{aligned}
\int E_j E_l^{p-1}
&\lesssim 2^{Cb}\int H_j^{r-1}(K_j*H_l)\\
&\lesssim 2^{Cb-hd/p}m_j^{r-1}(m_j+\|D_{j,h}\|_r).
\end{aligned}
$$
The order of the factors matters. We have averaged the first power of the
fine-scale mass $H_l$, for which \eqref{eq:increment} applies for all $p$.
Summing in $j$ gives a bound by $C2^{Cb-hd/p}(T+hA^r)$.
Alternatively apply H\"older directly to $\|E_j\|_p\|E_l\|_p^{p-1}$ and use
\eqref{eq:single} on both levels. Together these estimates give
\begin{equation}\label{eq:nearfar}
\sum_{j,j+h\in J}\int E_j E_{j+h}^{p-1}
\lesssim\min\{b^{1-p}T,\ 2^{Cb-ch}(T+hA^r)\}.
\end{equation}
For $p\ge2$ we also have the reverse product bound. In this range $r-1\le1$,
so Jensen's inequality and \eqref{eq:increment} give
$$
\av_Q H_l^{r-1}\le(\av_Q H_l)^{r-1},\quad
\int E_j^{p-1}E_l\lesssim
2^{Cb-hd(r-1)/p}m_j(m_j+\|D_{j,h}\|_r)^{r-1}.
$$
Summation in $j$ and the direct estimate then give \eqref{eq:nearfar}
with the powers interchanged, possibly with a smaller $c$.

For the sum over $J$, separate the levels into residue classes modulo
$B=\lceil C_3 b\rceil$, where $C_3$ is large enough that $Cb-ch\le-ch/2$
for $h\ge B$ in \eqref{eq:nearfar}. For one class $I$, telescoping the
$p$th power of the tails gives
$$
\begin{aligned}
\left(\sum_{j\in I}E_j\right)^p
&\le p\sum_{j\in I} E_j\left(\sum_{l\in I,\ l\ge j}E_l\right)^{p-1}\\
&\lesssim_p\sum_{\substack{j,l\in I\\j\le l}}(1+l-j)^{2\max(p-2,0)}
E_j E_l^{p-1}.
\end{aligned}
$$
For $p\le2$ use subadditivity. For $p>2$ apply Jensen's inequality with weights
proportional to $(1+l-j)^{-2}$ in the tail. By H\"older over the $B$ classes,
the diagonal estimate from \eqref{eq:single} and \eqref{eq:nearfar},
$$
\left\|\sum_{j\in J} E_j\right\|_p^p
\lesssim B^{p-1}\left(b^{1-p}T+
\sum_{h\ge B}(1+h)^{2\max(p-2,0)}2^{-ch/2}(T+hA^r)\right)
\lesssim T+A^r .
$$
The exponential tail absorbs the factor $B^{p-1}$. This bounds
$\|\partial_i\Psi\|_{\F^u_{p,1}}^p$ uniformly in $b$. For $1<q<p$ interpolate
pointwise in the sequence variable between one and $p$, and then apply H\"older
in space. Since $1/q=1-\lambda+\lambda/p$, \eqref{eq:pp} gives the gain
$b^{-\lambda/r}$. For $q\ge p$, use $\ell^p\subseteq\ell^q$. For $\Psi$ itself
the argument with $u=s$ gives the required bound with a constant depending
on $b$.
\end{proof}

\subsection{Completion of the approximation argument}

\begin{proof}[Proof of Theorem~\ref{th:direction}]
Assume $k\le p$. All the tests in \eqref{eq:detect} are
smooth with compact support. The inputs of Lemma~\ref{lem:dual}
have compact Fourier support away from zero, so the distributional
pairings with these tests also equal their annular pairings.
By \eqref{eq:decomp}, \eqref{eq:detect} and Lemma~\ref{lem:cutoff},
$$
\sum_{Q\in\cS,\ j(Q)\in J}a_Q^r
\le (C_b G+C b^{-\lambda/r} H)(T_J+A^r)^{1/p}.
$$
Here we passed from finite subfamilies by monotone convergence.
The coefficient in front of $H$ is independent of $L$.
Take expectations and apply \eqref{eq:energy} and Jensen to get
$$
\E T_J\le C_b A^r+
(C_bG+C b^{-\lambda/r}H)(\E T_J+A^r)^{1/p}.
$$
Young's inequality and \eqref{eq:recover}, on enlarging the level
window, give
$$
\|f\|_{\F^{-s}_{r,1}}\le C_b(A+G)+C b^{-\lambda/r}H .
$$
Choose $b$ sufficiently large for \eqref{eq:dual} and apply
Lemma~\ref{lem:dual}. Section~\ref{sec:negative} proves necessity.
\end{proof}

\section{A Lorentz refinement and the periodic problem}\label{sec:lorentz}
\subsection{Lorentz norms of the cube masses}

For $1\le a<\infty$ we prove a version of \eqref{eq:graph} with a Lorentz norm
in the space variable. The issue is to bound all boundary cubes in one norm while
keeping the coefficient used in the absorption independent of the depth $L$.
For $f\in\cS_0$ we shall show
\begin{equation}\label{eq:lorgraph}
\left\|\sum_j2^{-js}|\Delta_j f|\right\|_{L^{r,a}}
\lesssim A+
\left\|\sup_j2^{-js}|\Delta_j P f|\right\|_{L^{r,a}} .
\end{equation}
On a measure space $(S,\mu)$ write $d_v(\lambda)=\mu\{|v|>\lambda\}$.
We use a Banach norm for $L^{r,a}$ equivalent to the rearrangement norm,
so that
$$
\|v\|_{L^{r,a}}^a\sim
\int_0^\infty\lambda^{a-1} d_v(\lambda)^{a/r}\,d\lambda
\sim \sum_{k\in\Z}2^{ka}d_v(2^k)^{a/r}.
$$
For two distinct finite Lebesgue exponents strictly on opposite sides of $r$
we use the real interpolation formula of \cite[Theorem~5.3.1]{BL}.
For the couple $(L^1,L^\infty)$, including on discrete spaces, the identity
$K(t,v)=\int_0^t v^*(u)\,du$ for the decreasing rearrangement $v^*$ gives
$(L^1,L^\infty)_{1-1/r,a}=L^{r,a}$. Indeed
$$
t^{1/r}v^*(t)\le t^{1/r-1}K(t,v)
=\int_0^1 z^{-1/r}(tz)^{1/r}v^*(tz)\,dz .
$$
Take $L^a(dt/t)$ norms and use Minkowski's inequality, valid also at $a=1$.
The maximal theorem at neighboring Lebesgue exponents gives boundedness
on $L^{r,a}$ and $L^{p,a'}$.

We spell out the duality used on $\R^d$ and $\T^d$. For $1<m<\infty$ and
$1\le v\le\infty$, the associate norm of $L^{m',v'}$ is equivalent to the
$L^{m,v}$ norm. One direction follows from rearrangement and H\"older's
inequality. For the other, take a nonnegative bounded function $g$ of finite
support measure. Choose nested sets $E_j$ of measure $2^j$ on which the
largest values of $g$ occur, splitting level sets as needed and using only
$j\le0$ on the torus. For finitely supported $c_j\ge0$ set
$w=\sum_j c_j2^{-j/m'}\ind_{E_j}$. On $2^{i-1}<t\le2^i$ we have
$$
t^{1/m'}w^*(t)\le\sum_{j\ge i}2^{-(j-i)/m'}c_j,\quad
\int gw\ge\sum_j c_j2^{j/m}g^*(2^j).
$$
Young's inequality gives $\|w\|_{L^{m',v'}}\lesssim\|c\|_{\ell^{v'}}$.
Taking the supremum for $\|c\|_{\ell^{v'}}\le1$ controls the dyadic
rearrangement norm of $g$. Truncation and monotone convergence remove
the restrictions on $g$. For $a<\infty$ the norm of $L^{r,a}$ is
order continuous by the distribution formula above. Thus testing a continuous
functional on indicators and applying the Radon--Nikodym theorem locally
gives a density in $L^{p,a'}$, including $L^{p,\infty}$ when $a=1$.

Give each cube in our finite window $J$ mass $|Q|$ as a point of
a discrete measure space $\mathcal V$. Set
$$
D=\|(h_Q)_Q\|_{L^{r,a}(\cV)},\quad
D_{\cS}=\|(h_Q\ind_{\cS}(Q))_Q\|_{L^{r,a}(\cV)}.
$$
We have
\begin{equation}\label{eq:lorrecover}
\left\|\sum_{j\in J}2^{-js}|\Delta_j f|\right\|_{L^{r,a}}
\lesssim D+A.
\end{equation}
Indeed the arguments for Lemma~\ref{lem:stack} and
\eqref{eq:recover} use only the scalar maximal theorem on the
associate space and duality. The supremum of $h_Q\ind_Q$ in physical
space has distribution bounded by the distribution of $(h_Q)$ on
$\cV$. The contributions of $V_*$ and $\sum W_j$ are at most $CA$,
since $\||Q|^{-1/r}\ind_Q\|_{L^{r,a}}$ is independent of $Q$.

Conversely, with $B=\sup_{Q\in\cS}h_Q\ind_Q$ in physical space, we have
\begin{equation}\label{eq:selected}
D_{\cS}\lesssim \|B\|_{L^{r,a}}+A
\lesssim_\tau \left\|\sup_i 2^{-is}|\Delta_i P f|\right\|_{L^{r,a}}+A .
\end{equation}
For the first bound group the selected cubes with $h_Q>\lambda$
under their maximal members. Equation \eqref{eq:local} gives
$$
\sum_{Q\in\cS:\,h_Q>\lambda}|Q|
\lesssim\lambda^{-1}\int_{\{B>\lambda\}}(B+V_*)
\le\lambda^{-1}\int_{\{B+V_*>\lambda\}}(B+V_*).
$$
Take $\lambda=2^k$ and multiply by $2^{kr}$. The right side is
bounded by a constant times
$$
\sum_{l\ge k}2^{-(l-k)(r-1)}\,2^{lr}|\{B+V_*>2^l\}|.
$$
Take the $\ell^{a/r}$ quasi-norm, using subadditivity of the
$(a/r)$th power when $a<r$. This proves the first bound.
The second follows from \eqref{eq:analysis}.

\subsection{A bound independent of the depth}

Let $D_{\rm edge}$ denote the discrete norm restricted to the
noninterior descendants with both levels in $J$. We show
\begin{equation}\label{eq:propagate}
D\le C(D_{\rm edge}+D_{\cS})+C_L A,
\end{equation}
where $C$ is independent of $\tau,L$. Freeze the coefficients in
\eqref{eq:split}. For each interior $R$ at depth $L$ below $Q$
set $(Uz)_R=N^{1/r}w_Rz_Q$, $N=2^{Ld}$, and set the other entries
to zero. Use only pairs in the window.

For each $m\ge1$ write $D_m=N^{-m/r}U^m$ and give the target the measure
$N^m\mu$, where $\mu(\{Q\})=|Q|$. The path weights have sum at most one over
descendants of a fixed cube and each descendant has a unique ancestor. Hence
$$
\|D_m z\|_{L^1(N^m\mu)}\le\|z\|_{L^1(\mu)},\quad
\|D_m z\|_{L^\infty(N^m\mu)}\le\theta^m\|z\|_{L^\infty(\mu)}.
$$
Interpolation on these two measure spaces bounds the $L^{r,a}$ operator norm by
$C_{r,a}\theta^{m(1-1/r)}$. Multiplying the measure by $N^m$ multiplies the
Lorentz norm by $N^{m/r}$, exactly restoring the omitted factor. This proves
$$
\|U^m\|_{L^{r,a}(\mu)\to L^{r,a}(\mu)}\le C_{r,a}\theta^{m(1-1/r)} .
$$
The argument also bounds one step with $\theta=1$ for any nonnegative weights
of sum at most one per parent.

With $h=(h_Q)_Q$, the vector $h-Uh$ consists of the noninterior
terms, the initial $L$ levels and the normalized errors from
\eqref{eq:split}. For each $Q$ the errors can be obtained by one step from the sequence
$(h_Q\ind_{\cS}(Q)+C_L|Q|^{-1/r}e_Q)_Q$, taking weights
$z'_R/(a_Q\ind_{\cS}(Q)+C_Le_Q)$ and setting them to zero for zero denominator.
Their sums are at most one by \eqref{eq:split}. The term involving $e_Q$
costs at most $C_LA$ by \eqref{eq:e} and the triangle inequality on individual
entries. The same argument bounds each initial level by $CA$. On this finite
window $U$ is nilpotent. Summing the geometric norm bounds for
$h=\sum_{m\ge0}U^m(h-Uh)$ now gives \eqref{eq:propagate}.

\subsection{Boundary terms on the whole window}

Fix a threshold $\lambda>0$. Let $X_j$ be the total mass in $\cV$
of the level $j$ entries with $h_Q>\lambda$ and $Y_j$ the part
contributing to the boundary norm. On the initial levels take $Y_j=0$.
Given the translation modulo $2^{-j}$, all the $X_i$ for $i\ge j$
are known, and the conditional expectation of $Y_j$ is at most
$\eta X_j$. We require no assertion that the preceding boundary
choices are known under this conditioning.

Write $X=\sum X_j$, $Y=\sum Y_j$ and $S_j=\sum_{i\ge j}X_i$ in this
subsection. For $u\ge1$ the inequality
$Y^u\le u\sum_j Y_j S_j^{u-1}$, obtained by adding in decreasing
order of levels, gives $\E Y^u\le u\eta\E X^u$. For $0<u<1$,
$$
\begin{aligned}
\Prob(Y>t)
&\le\Prob(X>t/\eta)+t^{-1}\E\sum_j Y_j\ind_{\{S_j\le t/\eta\}}\\
&\le\Prob(X>t/\eta)+\eta t^{-1}\E\min(X,t/\eta).
\end{aligned}
$$
Indeed the sum of the $X_j$ for which $S_j\le t/\eta$ is at most
$\min(X,t/\eta)$ since these indices form a tail. The indicators are known
under the same conditioning as $X_j$. For $0<u<1$, integration of the second
term uses Tonelli's theorem and
$$
u\eta\int_0^\infty t^{u-2}\min(X,t/\eta)\,dt
=(\eta X)^u+\frac{u}{1-u}(\eta X)^u.
$$
The first term contributes $\eta^u\E X^u$. Thus
$\E Y^u\le C_u\eta^u\E X^u$.
Apply these inequalities at $u=a/r$ and integrate over $\lambda$.
The distribution function formula yields
$$
(\E D_{\rm edge}^a)^{1/a}\lesssim_{r,a}
\eta^{\min(1/r,1/a)}(\E D^a)^{1/a}.
$$
All the norms are finite on a finite window by the one-level bound.
Choose $\tau$ small and then $L$ large so as to absorb the last
estimate into \eqref{eq:propagate} in $a$th mean. Equations
\eqref{eq:selected} and \eqref{eq:lorrecover} now prove
\eqref{eq:lorgraph}.

\subsection{The gradient of the bounded solution}

\begin{proof}[Proof of Theorem~\ref{th:lorentz}]
On the torus use the translated unit cube as root, with uniform translation,
and take levels $j\ge0$. Use the inhomogeneous partition on nonzero lattice
frequencies, prescribing value zero at the origin. The bottom band consists
of finitely many modes. Exact tests supported inside the cubes extend periodically
and have zero integral. For $j\ge0$ the periodized kernels satisfy
$$
\sum_{n\in\Z^d}K_j(x+n)\lesssim 2^{jd}(1+2^j\dist(x,\Z^d))^{-d-2}.
$$
The nearest translates have this bound and the others contribute $O(2^{-2j})$.
In \eqref{eq:analysis} we can periodize the estimates for the filtered tests
before integration. The low band at frequency zero causes no extra term since
the tests have zero mean. The conditional boundary count is unchanged modulo the
unit cube and all ancestor sums only decrease when restricted to this tree.
This proves \eqref{eq:lorgraph} on mean-zero trigonometric polynomials.

Let $p=d$, $s=1$ and $1<b\le\infty$, and take $a=b'<\infty$.
For $1\le q\le\infty$ denote by $X_q$ the space with seminorm
$$
\|U\|_{X_q}
=\left\|\|(2^j\Delta_j U)_{j\ge0}\|_{\ell^q}\right\|_{L^{d,b}} .
$$
Dualizing \eqref{eq:lorgraph} as in \eqref{eq:duality} gives
$U=Y+V$ modulo constants, with
\begin{equation}\label{eq:lorlift}
\dd V=0,\quad \|Y\|_\infty+\|V\|_{X_1}\lesssim\|U\|_{X_\infty}.
\end{equation}
To see this, extend the functional $\Pair Uf$ on the graph of
$f\mapsto (2^{-j}\Delta_jPf)_{j\ge0}$, using the sum norm on
$L^1\oplus L^{r,a}(c_0)$. The bound follows by pairing the frequency supremum
for $U$ with the sum for $f$ in \eqref{eq:lorgraph}. Enlarged cutoffs are
allowed because the scalar maximal theorem on $L^{d,b}$ gives the bound for a
sum by duality. Scalar Lorentz duality gives a density $v_j\in L^{d,b}$ for
each coordinate. Testing any finite set $I$ of coordinates against their
pointwise phases times one nonnegative function in $L^{r,a}$ gives
$$
\left\|\sum_{j\in I}|v_j|\right\|_{L^{d,b}}\lesssim \|U\|_{X_\infty}.
$$
By the Fatou property the bound holds for the full sum. Synthesis of the closed
correction uses the maximal theorem on $L^{r,a}$, testing the sum against a
single function as in Section~\ref{sec:forms}. This argument uses no norm
approximation in weak $L^d$.

For $U\in X_2$, the inclusions $X_1\subset X_2\subset X_\infty$ give
$\|Y\|_{X_2}\lesssim\|U\|_{X_2}$. Here $\|U\|_{X_2}\sim\|\nabla U\|_{L^{d,b}}$. To verify this, let $|D|$ have
symbol $2\pi|n|$ and work on the nonzero modes. The analysis and synthesis
operators with symbols $2^j\Delta_j|D|^{-1}$ and
$2^{-j}|D|\widetilde\Delta_j$ have square-function bounds at every Lebesgue
exponent $1<m<\infty$. Indeed signed finite sums of either family have
uniform $L^2$ bounds by finite overlap. Their kernels and first derivatives
are bounded by $C\dist(x,\Z^d)^{-d}$ and $C\dist(x,\Z^d)^{-d-1}$,
respectively, by summing the periodized annular bounds on both sides of
$2^j\dist(x,\Z^d)=1$. Thus the Calder\'on--Zygmund theorem gives uniform
$L^m$ bounds. Random signs and the
Khintchine inequality give the analysis bound, and duality the synthesis
bound. Interpolating between two exponents strictly on opposite sides of $d$
gives the Lorentz bounds. For the $\ell^2$-valued spaces the interpolation
formula follows from the scalar one by taking the length of the sequence
and lifting each scalar decomposition along its pointwise unit direction.
The synthesis following analysis is the identity on nonzero modes.
Riesz transform bounds give the equivalence of the $|D|$ and gradient norms.

Take the vector field $U=-\nabla|D|^{-2}g$ and identify it with
$\iota_U\mathrm{vol}$. Its exterior derivative is $g\,\mathrm{vol}$
and $\|\nabla U\|_{L^{d,b}}\lesssim\|g\|_{L^{d,b}}$.
Equation \eqref{eq:lorlift} gives the result, subtracting the mean of
$Y$ if necessary. For $b=1$ the same initial field is already bounded
by Lorentz H\"older, since the kernel of $\nabla|D|^{-2}$ belongs to weak $L^{d/(d-1)}$.
Indeed the localized kernels are bounded by
$C2^{-j}2^{jd}(1+2^j\dist(x,\Z^d))^{-d-2}$. Summing on either side of
$2^j\dist(x,\Z^d)=1$ gives $C\dist(x,\Z^d)^{1-d}$. The gradient bound still
follows from the double Riesz transforms.

With $R_j=\partial_j|D|^{-1}$ apply the result to $g=|D|F$ for
mean-zero $F$ with gradient in $L^{d,b}$. Then
$F=\sum_j R_jY_j$ and the components are bounded with gradients
in $L^{d,b}$. For $b\ge d$ these spaces contain $W^{1,d}$ and
embed in BMO by Poincar\'e's inequality and the local $L^1$ bound
for weak $L^d$.
\end{proof}

\section{Two forms of the periodic decomposition}\label{sec:example}

In the question following Remark~2 of \cite{BB03}, the weak requirement
on a space $X$ is that every mean-zero $F\in X$ have the form
$\sum_j R_jY_j$ with bounded $Y_j$. The stronger requirement is that
one can take the $Y_j$ in $L^\infty\cap X$ when the $R_j$ are bounded
on $X$. We finish with a family for which the two requirements can be
distinguished by finite-dimensional data. We work over the complex
scalars and take the symbols of $R_j$ to be $n_j/|n|$ for this section.
The change of constant phase does not affect either requirement.

Let $A=C^{2d+6}(\mathbb S^{d-1})$ and let $\sigma$ denote normalized
surface measure. Define $L(h)$ by zero mean and coefficients
$$
\widehat{L(h)}(n)=|n|^{-d}h(n/|n|)\quad(n\ne0).
$$
Fix distinct points $x_1,\ldots,x_m$ of the torus and smooth angular
functions $u_1,\ldots,u_m$, with $u_1=1$. Set
$$
\begin{aligned}
G(h)&=\sum_{\nu=1}^m L(u_\nu h)(\,\cdot-x_\nu),\quad
U=\operatorname{span}\{u_1,\ldots,u_m\},\\
X_U&=W^{1,d}_\#(\T^d)\oplus G(A),
\end{aligned}
$$
with $\|w+G(h)\|_{X_U}=\|w\|_{W^{1,d}}+\|h\|_{A}$, where the subscript
$\#$ denotes zero mean.
The points are fixed and no translation invariance of $X_U$ is assumed.

\begin{proposition}\label{pr:angular}
These are Banach spaces invariant under the Riesz transforms, contained
in the mean-zero space with weak $L^d$ gradient. They all satisfy the
weak requirement. The stronger requirement holds precisely when
\begin{equation}\label{eq:angular}
\{v\in C^\infty(\mathbb S^{d-1}):\theta_j v\in U
\text{ for every }1\le j\le d\}=\{0\},
\end{equation}
where $\theta_j$ are the coordinate functions on the sphere.
\end{proposition}

\begin{proof}
First, in a neighborhood of the origin,
\begin{equation}\label{eq:log}
L(h)(x)=|\mathbb S^{d-1}|\left(\int h\,d\sigma\right)
\log(1/|x|)+O(\|h\|_A),\quad
|\nabla L(h)(x)|\lesssim\|h\|_A/|x| .
\end{equation}
To prove this take a radial cutoff $\chi$ equal to one near zero with compact
support and set $\varphi(\xi)=\chi(\xi)-\chi(2\xi)$. Let
$A_h(\xi)=\varphi(\xi)|\xi|^{-d}h(\xi/|\xi|)$. The piece of $L(h)$ at level
$k\ge0$ is the periodization of $\check A_h(2^k\,\cdot\,)$. Integrating by parts
$d+2$ times in the Euclidean formula bounds the periodic piece and its
derivatives of orders $a=0,1$ by
$$
C\|h\|_A2^{ka}(1+2^k\dist(x,\Z^d))^{-d-2}.
$$
Only finitely many low modes remain. At zero the nonzero translates give
$O(2^{-k}\|h\|_A)$ in total. The central value equals
$$
\check A_h(0)=|\mathbb S^{d-1}|\int h\,d\sigma
\int_0^\infty(\chi(t)-\chi(2t))\,\frac{dt}{t}
=|\mathbb S^{d-1}|\log 2\int h\,d\sigma .
$$
For $2^k|x|\le1$ replace each piece by its value at zero with total error
$O(\|h\|_A\sum_{2^k|x|\le1}2^k|x|)=O(\|h\|_A)$. The remaining pieces have
bounded sum by decay. Counting the first set of levels proves the logarithmic
formula. The same split for the derivatives gives the gradient estimate.
These bounds give a locally integrable distributional derivative across the
origin, since integration by parts on the punctured domain costs
$O(\rho^{d-1}\log(1/\rho))$ on the sphere of radius $\rho$.

For $h\ne0$, at $x_1+2^{-k}y$ the level $k$ piece of $G(h)$ tends to
$\check A_h(y)$ as $k\to\infty$ since $u_1=1$ and the other centers are distinct.
This limit is nonzero for some $y$ by Fourier uniqueness. For
$w\in W^{1,d}$ we have $\|\Delta_k w\|_\infty\lesssim
2^k\|\Delta_k w\|_d\lesssim\|\nabla w\|_d$, so approximation by trigonometric
polynomials gives $\|\Delta_k w\|_\infty\to0$. Hence the sum defining $X_U$ is
direct and the stated norm makes it complete. Moreover $R_jG(h)=G(\theta_jh)$,
so $R_j$ is bounded on the direct sum. Formula \eqref{eq:log} at the finitely
many centers gives the weak $L^d$ gradient bound.

Let $K=\{h\in A:\int hu\,d\sigma=0\text{ for every }u\in U\}$.
If $w+G(h)$ is bounded with $w\in W^{1,d}_\#$, then $h\in K$.
Indeed the averages of $w$ on balls about any fixed point of radii
$2^{-k}$ are $o(k)$, since consecutive averages differ by a quantity
bounded by the local gradient $L^d$ norm, which tends to zero.
Now use \eqref{eq:log} at every center. Conversely $G(h)$ is bounded
whenever $h\in K$.

The weak requirement follows from Theorem~\ref{th:lorentz} with $b=\infty$,
after changing the constant phase. The strong requirement is equivalent to
$A=\sum_j\theta_jK$. Indeed apply a strong decomposition to $G(h)$.
The preceding boundedness test puts the angular factors of the coefficients
in $K$, and directness identifies $h$ with their sum after multiplication by
$\theta_j$. Conversely the Sobolev component has the decomposition of
\cite{BB03}, also obtained here at $b=d$. For $h=\sum_j\theta_j h_j$ with
$h_j\in K$, use $G(h)=\sum_jR_jG(h_j)$ with all $G(h_j)$ bounded.

The map $(h_j)\mapsto\sum_j\theta_j h_j$ on $A^d$ has right inverse
$h\mapsto(\theta_jh)_j$. The image of $K^d$ is closed and of finite
codimension since $K^d$ is closed of finite codimension and its sum
with the kernel is closed. A functional $\Lambda$ annihilating this
image has $\theta_j\Lambda$ represented by a density in $U$ for
every $j$. Hence $\Lambda=\sum_j\theta_j(\theta_j\Lambda)$ is itself
given by a smooth density. Conversely each $v$ on the left of
\eqref{eq:angular} gives an annihilator by integration against $v$.
This proves the criterion.
\end{proof}

For $U=\operatorname{span}\{1\}$ the criterion holds since a constant vector
of the form $\theta v(\theta)$ must vanish for $d\ge2$. For
$U=\operatorname{span}\{1,\theta_1,\ldots,\theta_d\}$ the choice $v=1$
violates the criterion. A strong decomposition of $G(1)$ would force
$1=\sum_j\theta_jh_j$ with $h_j\in K$, which is impossible upon integration.
These spaces therefore separate the two properties even under invariance
by all Riesz transforms.

\clearpage
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}